\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\pp}[1]{(#1)^{+}}
\newcommand{\hs}{h^{*}}
\newcommand{\zenododoi}{10.5281/zenodo.25639908}
\setlist{itemsep=2pt,topsep=4pt}

\title{Every set of squares of total area $1$ can be packed\\ into a rectangle of area less than $1.29$}
\author{Junhui Choi\thanks{Independent researcher. The proof, the certificate, the programs and the text were produced by the AI system Claude Opus 5.6 (Anthropic); see Section~\ref{sec:ai} for who did what. The certificate and the programs are available at \href{https://doi.org/\zenododoi}{doi:\zenododoi}.}}
\date{26 December 2026 \quad (version 1, not peer reviewed)}

\hypersetup{pdfauthor={Junhui Choi},pdftitle={Every set of squares of total area 1 can be packed into a rectangle of area less than 1.29}}

\begin{document}
\maketitle

\begin{abstract}
\noindent
In 1966 L.~Moser asked for the smallest number $A$ such that every set of squares of total area $1$ can be packed into some rectangle of area $A$. The paper gives a computer-assisted proof that $A<1.29$. The best bounds found in a literature search were $1.2440<A<1.3699$ (Novotn\'y 1995; Hougardy and Ilhan 2014). As in earlier work of Hougardy, the possible sizes of the largest squares are divided into boxes, the largest squares get fixed places, and the remaining squares are packed in shelves. The proof differs from that work in three points: two theorems on shelf packing take the number of squares in a shelf into account; the side lengths of the rectangles are linear functions of the sizes (Novotn\'y already used rectangles that depend on the sizes); and each box has a tree of layouts, in which a condition that fails for one layout becomes an assumption for the next one. The certificate consists of $2\,484\,170$ boxes and was checked completely by three programs with rigorous arithmetic. The implication from the conditions on the certificate to the bound has been formalized in Lean~4; the check of the certificate itself has not. A small certificate with $1606$ boxes proves $A<1.3698$. The method, the proof, the programs and the text were produced by the AI system Claude Opus 5.6 in a project initiated and directed by the author; no mathematician has reviewed them yet.
\end{abstract}

\section{Introduction}\label{sec:intro}

To \emph{pack} a set of squares into a rectangle means to place the squares inside the rectangle, with sides parallel to the sides of the rectangle and with pairwise disjoint interiors. In 1966 Leo Moser~\cite{Moser} asked for the smallest number $A$ such that every set of squares of total area $1$ can be packed into some rectangle of area $A$. The rectangle may depend on the set. Table~\ref{tab:bounds} lists the bounds that we found in the literature. For more background, \cite{H11} refers to~\cite{MoserW,CFG,BMP}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
bound & source & remark \\ \midrule
$A\le2$ & Moon, Moser 1967 \cite{MM67} & \\
$A<1.733$ & Kleitman, Krieger 1970 \cite{KK70} & \\
$A<1.633$ & Kleitman, Krieger 1975 \cite{KK75} & \\
$A<1.53$ & Novotn\'y 1996 \cite{N96} & \\
$A\le2867/2048=1.39990\ldots$ & Hougardy 2011 \cite{H11} & computer-assisted \\
$A\le5611/4096=1.36987\ldots$ & Hougardy, Ilhan 2014 \cite{H14,Ilhan} & web page and thesis \\
$A<1.29$ & this paper & computer-assisted, not peer reviewed \\ \midrule
$A\ge(2+\sqrt3)/3=1.24401\ldots$ & Novotn\'y 1995 \cite{N95} & \\
\bottomrule
\end{tabular}
\caption{Bounds for Moser's constant $A$. The bounds up to 2011 are quoted from \cite{H11}.}
\label{tab:bounds}
\end{table}

The lower bound comes from a set of four squares, one of area $1/2$ and three of area $1/6$ \cite{H11,Neu}. According to \cite{Neu}, Novotn\'y~\cite{N99} and Platz~\cite{Platz} proved that a rectangle of area $(2+\sqrt3)/3$ is sufficient for every set of at most five and at most eleven squares, respectively.

\begin{theorem}\label{thm:main}
Every finite or infinite set of squares of total area $1$ can be packed into a rectangle of area
\[ \alpha=\frac{1418369999831}{2^{40}}=1.28999999999996\ldots. \]
Hence $A<1.29$.
\end{theorem}

The proof has a written part and a finite computation. Sections~\ref{sec:shelf} to~\ref{sec:cover} show that a list of numbers, called a certificate, implies a bound for $A$ if it satisfies certain inequalities. Section~\ref{sec:comp} describes the certificate for Theorem~\ref{thm:main} and the programs that check it.

\subsection{Outline and differences from earlier work}

Let $x_1\ge x_2\ge\cdots$ be the sizes (side lengths) of the squares. As in \cite{H11}, we divide the possible values of the largest sizes into intervals. A choice of an interval for each of the first $40$ sizes is called a \emph{box}. For a set whose sizes lie in a given box, the first few squares get places in a rectangle by a fixed rule. The other squares, the \emph{tail}, are packed greedily in shelves into the free parts of the rectangle. A theorem on shelf packing guarantees that the tail fits if its area is smaller than an explicit bound. The main differences from~\cite{H11} are the following.
\begin{enumerate}[label=(\arabic*)]
\item The bounds for the tail use the number of squares that fit into a shelf (Theorem~\ref{thm:A}; for related bounds see Section~\ref{sec:prior}) and the sizes of further squares (Theorem~\ref{thm:B}). Theorem~\ref{thm:A} applies to several free rectangles at once.
\item The side lengths of the rectangle are linear functions of the sizes $x_i$. Rectangles that depend on the sizes were already used by Moon and Moser and by Novotn\'y, see Section~\ref{sec:prior}.
\item A box does not need a single layout that works for all sets in the box. If a condition of a layout can fail, then its failure is an inequality for the sizes, and this inequality may be used as an assumption for another layout. So each box has a finite tree of layouts (Section~\ref{sec:tree}).
\end{enumerate}
The method of \cite{H11} needed $5\,365\,339$ cases for the bound $2867/2048<1.4$ (Table~2 there) and, with a faster search, $14\,078\,192$ cases for the bound $5611/4096$ \cite{H14}. The present method needs $513$ boxes for the bound $1.4$, $1606$ boxes for a bound below $5611/4096$, and $2\,484\,170$ boxes for $1.29$. These numbers can be compared only roughly: a box here has a tree of layouts, and the trees have $2135$, $9040$ and $20\,277\,634$ nodes altogether.

\section{Shelf packing}\label{sec:shelf}

All squares are placed with sides parallel to the sides of the rectangles and with disjoint interiors. A set of squares is described by the sequence of its sizes
\[ x_1\ge x_2\ge\cdots\ge0,\qquad \sum_i x_i^2<\infty, \]
where a finite set is continued by zeros. Since the total area is finite, only finitely many squares are larger than any given positive number, so every set can be listed in this way. Squares of size $0$ are ignored.

\subsection{The procedure}

Let rectangles $R_1,\dots,R_m$ be given. Let $a_j$ be the side of $R_j$ in the direction of the shelves and $b_j$ the other side. The rectangles are used in this order, and the squares are placed in decreasing order. Let $s$ be the size of the current square.
\begin{itemize}
\item If nothing has been placed in $R_j$ yet and $\min(a_j,b_j)<s$, then $R_j$ is skipped.
\item The first square in $R_j$ is placed in a corner and starts the first shelf. The next squares are placed next to each other in the same shelf. If the total width of the shelf would exceed $a_j$, the square starts a new shelf directly above the old one. The height of a shelf is the size of its first square.
\item If the upper end of the new shelf would exceed $b_j$, then $R_j$ is closed, and this square is the next one for $R_{j+1}$.
\end{itemize}
The sizes do not increase, so no square is higher than its shelf. Therefore the squares do not overlap, and they stay inside the rectangles. If all rectangles have been closed or skipped and a square $z$ is left, we say that the procedure \emph{fails at} $z$. If it does not fail, all squares are packed. This is also true for infinite sequences, because the place of every square is fixed after finitely many steps and does not change later. See Figure~\ref{fig:shelf}, left.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.25,line cap=round]
\draw[thick] (0,0) rectangle (3.2,2.4);
\foreach \x/\s in {0/1,1/0.9,1.9/0.85} \draw[fill=black!10] (\x,0) rectangle ++(\s,\s);
\foreach \x/\s in {0/0.8,0.8/0.75,1.55/0.7,2.25/0.65} \draw[fill=black!10] (\x,1) rectangle ++(\s,\s);
\foreach \x/\s in {0/0.55,0.55/0.5,1.05/0.5,1.55/0.45,2/0.4,2.4/0.4} \draw[fill=black!10] (\x,1.8) rectangle ++(\s,\s);
\draw[dashed] (0,1) -- (3.2,1) (0,1.8) -- (3.2,1.8);
\node at (0.5,0.5) {$h_1$}; \node at (0.4,1.4) {$h_2$}; \node at (0.27,2.07) {$h_3$};
\begin{scope}[xshift=4.3cm,yshift=0.4cm]
\draw[thick] (0,0) rectangle (2.3,1.6);
\draw[fill=black!10] (0,0) rectangle (0.8,0.8) (0.8,0) rectangle (1.4,0.6);
\draw[dashed] (0,0.8) -- (2.3,0.8) (1.4,0) -- (1.4,0.8);
\node at (0.4,0.4) {$x_f$}; \node at (1.15,1.2) {free}; \node at (1.85,0.4) {free}; \node at (1.15,-0.3) {type 0};
\end{scope}
\begin{scope}[xshift=7.3cm,yshift=0.4cm]
\draw[thick] (0,0) rectangle (2.3,1.6);
\draw[fill=black!10] (0,0) rectangle (0.8,0.8) (0.8,0) rectangle (1.4,0.6);
\draw[dashed] (0,0.8) -- (1.4,0.8) (1.4,0) -- (1.4,1.6);
\node at (0.4,0.4) {$x_f$}; \node at (0.7,1.2) {free}; \node at (1.85,0.8) {free}; \node at (1.15,-0.3) {type 1};
\end{scope}
\end{tikzpicture}
\caption{Left: three shelves; the first squares of the shelves have sizes $h_1\ge h_2\ge h_3$. Right: the two types of a cutting step in Section~\ref{sec:layout} for a row of two squares.}
\label{fig:shelf}
\end{figure}

\subsection{One shelf and one rectangle}

\begin{lemma}\label{lem:row}
Let a shelf of length $a$ start with a square of size $h$, and suppose that it ends because the next square, of size $h'$ with $0<h'\le h\le a$, does not fit. Let $n\ge1$ be an integer with $nh\le a$. Then the total area $F$ of the squares in the shelf satisfies
\[ F-h^2+h'^2\ \ge\ h'\max(nh',\,a-h). \]
\end{lemma}
\begin{proof}
Let $w$ be the total width of the squares in the shelf, so $w+h'>a$. All these squares have size at most $h$. Their number $c$ satisfies $ch\ge w>a-h'\ge a-h\ge(n-1)h$, hence $c\ge n$. All of them have size at least $h'$, so the squares other than the first one have total area at least $(n-1)h'^2$. Their total width is $w-h>a-h-h'$, and $s^2\ge h's$ for each of them, so their total area is also at least $(a-h-h')h'$. Add $h'^2$ to both estimates.
\end{proof}

For an integer $n\ge1$ and a shelf direction with side $a$ put $\hs=a/(n+1)$ and $D=n\hs=a-\hs$. We write $\pp t=\max(0,t)$.

\begin{lemma}\label{lem:rect}
Let a rectangle with side $a$ in the direction of the shelves and other side $b$ be started with a square of size $y\le b$ and closed by a square of size $z>0$. Let $ny\le a$ and $S\ge0$. Then the total area $F$ of the squares placed in the rectangle satisfies
\[ F+z^2+S(y-z)\ \ge\ y^2+D(b-y)-E,\qquad E=\frac{(\pp{a+y-b-S})^2}{4(n+1)}. \]
\end{lemma}
\begin{proof}
Let $h_1=y\ge h_2\ge\cdots\ge h_R$ be the sizes of the first squares of the shelves, and put $h_{R+1}=z$. Since $z$ does not fit as a new shelf, $h_1+\cdots+h_{R+1}>b$. Let $F_t$ be the area in shelf~$t$. We have $nh_t\le ny\le a$, so Lemma~\ref{lem:row} gives
\[ F+z^2=y^2+\sum_{t=1}^{R}(F_t-h_t^2+h_{t+1}^2)\ \ge\ y^2+D\sum_{t=2}^{R+1}h_t+\sum_{t=1}^{R}g_t,\quad g_t=h_{t+1}\bigl(\max(nh_{t+1},a-h_t)-D\bigr). \]
Here $\sum_{t\ge2}h_t>b-y$, so it is enough to show that $\sum_tg_t+S(y-z)\ge-E$.

If $h_t\le\hs$, then $a-h_t\ge D$ and $g_t\ge h_{t+1}(\hs-h_t)\ge0$. If $h_{t+1}\ge\hs$, then $g_t\ge nh_{t+1}(h_{t+1}-\hs)\ge0$. The only remaining case is $h_i>\hs>h_{i+1}$, which happens for at most one index~$i$. If there is no such $i$, we are done. Otherwise put $h'=h_{i+1}$. Then $g_i\ge-h'\min(h_i-\hs,\,n(\hs-h'))$.

If $i\ge2$, then $g_{i-1}\ge nh_i(h_i-\hs)\ge h'(h_i-\hs)\ge-g_i$, and the sum is nonnegative.

Let $i=1$ and $u=\hs-h'>0$. Then $g_1\ge-nuh'$. For $t\ge2$ we have $h_t\le h'$, so $g_t\ge uh_{t+1}$, and $\sum_{t\ge2}g_t\ge u\sum_{t\ge3}h_t\ge u(b-y-h')$; if the right-hand side is negative, this holds because the left-hand side is nonnegative. Also $S(y-z)\ge S(\hs-h')=Su$. Together
\[ \sum_tg_t+S(y-z)\ \ge\ u\bigl(b-y+S-(n+1)h'\bigr)=-u\bigl(c-(n+1)u\bigr),\qquad c=a+y-b-S. \]
If $c\le0$, this is nonnegative. If $c>0$, then $u(c-(n+1)u)\le c^2/(4(n+1))$.
\end{proof}

\subsection{Two theorems for the tail}

\begin{theorem}[several rectangles]\label{thm:A}
Let $y$ be the largest size and $V$ the total area of a set of squares. Let $(a_j,b_j)$, $1\le j\le m$, be rectangles and $n_j\ge1$ integers with $n_jy\le a_j$. Put
\[ D_j=\frac{n_j}{n_j+1}\,a_j,\qquad S_j=D_{j+1}+\cdots+D_m,\qquad E_j=\frac{(\pp{a_j+y-b_j-S_j})^2}{4(n_j+1)}. \]
If
\begin{equation}\label{eq:A}
V<y^2+\sum_{j=1}^mD_j(b_j-y)-\sum_{j=1}^mE_j,
\end{equation}
then the whole set can be packed into the $m$ rectangles.
\end{theorem}
\begin{proof}
If $y=0$, there is nothing to pack, so let $y>0$. For $0<h\le y$ let $T_j(h)$ be the infimum of the total area up to and including the square at which the procedure fails, taken over all sequences that start with $h$ and for which the procedure with $R_j,\dots,R_m$ fails. We show by induction from $j=m+1$ down to $j=1$ that
\begin{equation}\label{eq:T}
T_j(h)\ \ge\ h^2+\sum_{l\ge j}D_l(b_l-h)-\sum_{l\ge j}E_l .
\end{equation}
For $j=m+1$ the square $h$ itself is left, and $T_{m+1}(h)=h^2$. Let $j\le m$. Since $a_j\ge n_jy\ge h$, the rectangle $R_j$ is skipped only if $b_j<h$. Then $D_j(b_j-h)<0$, and \eqref{eq:T} for $j$ is weaker than \eqref{eq:T} for $j+1$. If $R_j$ is not skipped, it is closed by some square $z$. By Lemma~\ref{lem:rect} with $S=S_j$ and by the induction hypothesis, the area $F$ in $R_j$ satisfies
\begin{align*}
F+T_{j+1}(z)&\ge F+z^2+S_j(h-z)+\sum_{l>j}D_l(b_l-h)-\sum_{l>j}E_l\\
&\ge h^2+D_j(b_j-h)-E_j+\sum_{l>j}D_l(b_l-h)-\sum_{l>j}E_l.
\end{align*}
Here we used that $E_j$ does not increase if $y$ is replaced by $h\le y$. This proves \eqref{eq:T}. If the procedure fails for the given set, then $V\ge T_1(y)$, which contradicts \eqref{eq:A}.
\end{proof}

The numbers $b_j$ may be arbitrary. For $m=0$ the theorem says only that $V<y^2$ is impossible.

\begin{remark}\label{rem:MM}
For one rectangle, the bound with $a-y$ in place of $D$ and without the term $E$ is the two-dimensional case of a theorem of Meir and Moser~\cite{MM68}: a set of squares with largest size $y\le\min(a,b)$ and total area at most $y^2+(a-y)(b-y)$ can be packed into an $a\times b$ rectangle. If $n=\lfloor a/y\rfloor$, then $D>a-y$, so Theorem~\ref{thm:A} guarantees a larger area if $E=0$, that is, if $b\ge a+y$. Otherwise it can be weaker, because $E$ is subtracted: for $a=b=1$ and $y=0.51$ the two bounds are $0.4726$ and $0.5002$. This comparison is not used in the proof.
\end{remark}

\begin{theorem}[one rectangle, more sizes known]\label{thm:B}
Let $t_1=y\ge t_2\ge t_3\ge\cdots$ be the sizes of a set of squares of total area $V$. Let $(a,b)$ be a rectangle and $n\ge1$ an integer with $ny\le a$. Put $\hs=a/(n+1)$, $D=n\hs$ and $E=(\pp{a+y-b})^2/(4(n+1))$. Let $J$ be a finite subset of $\{3,4,5,\dots\}$. If
\[ V<y^2+D(b-y)-E+\sum_{j\in J}t_j(t_j-\hs), \]
then the whole set can be packed into the rectangle.
\end{theorem}
\begin{proof}
If $y=0$, there is nothing to pack, so let $y>0$. Let $b<y$. Then $V\ge y^2+\sum_{j\in J}t_j^2\ge y^2+D(b-y)-E+\sum_{j\in J}t_j(t_j-\hs)$, which contradicts the assumption. Let $b\ge y$, and suppose that the procedure fails. Let $t_1,\dots,t_N$ be the sizes up to and including the square at which it fails. Define $\omega(x)=x/n$ for $x\ge\hs$ and $\omega(x)=x^2/D$ for $x\le\hs$. The two formulas agree at $\hs$, the function $\omega$ is increasing, and
\begin{equation}\label{eq:omega}
x^2=D\omega(x)+x(x-\hs)\quad(x\ge\hs),\qquad x^2=D\omega(x)\quad(x\le\hs).
\end{equation}
Consider a shelf that starts with $h$ and ends because $h'$ does not fit, and let $O$ be the set of its squares other than the first one. We claim that
\begin{equation}\label{eq:shelfomega}
D\sum_{x\in O}\omega(x)+D\omega(h')\ \ge\ Dh'+\pp{\hs-h}h'-\delta,
\end{equation}
where $\delta=h'\min(h-\hs,\,n(\hs-h'))$ if $h>\hs>h'$, and $\delta=0$ otherwise.
\begin{itemize}
\item Let $h'\ge\hs$. By the proof of Lemma~\ref{lem:row}, $O$ contains at least $n-1$ squares. We have $\omega(x)\ge h'/n$ for $x\in O$ and $\omega(h')=h'/n$, so $\sum_{x\in O}\omega(x)+\omega(h')\ge h'$.
\item Let $h\le\hs$. Then $x^2=D\omega(x)$ for all squares involved, and the area of $O$ is at least $(a-h-h')h'$. So the left-hand side is at least $(a-h)h'=Dh'+(\hs-h)h'$.
\item Let $h>\hs>h'$. For $x\ge h'$ we have $\omega(x)\ge xh'/D$. Indeed, if $x\le\hs$, then $x^2/D\ge xh'/D$, and if $x\ge\hs$, then $D\ge nh'$ gives $x/n\ge xh'/D$. Hence $D\sum_O\omega\ge(a-h-h')h'$. Since $\omega$ is increasing, also $D\sum_O\omega\ge(n-1)h'^2$. Add $D\omega(h')=h'^2$ to both estimates and take the larger one.
\end{itemize}
Now add \eqref{eq:shelfomega} for all shelves, with $h_1=y,h_2,\dots,h_{R+1}=t_N$ as in the proof of Lemma~\ref{lem:rect}, and add $D\omega(y)$ for the first square. By \eqref{eq:omega}, and since $h_2+\cdots+h_{R+1}>b-y$, the total area of the squares $t_1,\dots,t_N$ is at least
\[ y^2+D(b-y)+{\sum}'x(x-\hs)+\sum_t\pp{\hs-h_t}h_{t+1}-\delta_i . \]
Here $\sum'$ runs over all squares $t_2,\dots,t_N$ of size at least $\hs$, and $\delta_i$ is the value of $\delta$ for the only shelf $i$ with $h_i>\hs>h_{i+1}$, if it exists.
\begin{itemize}
\item If there is no such shelf, then $\delta_i=0$.
\item If $i=1$, then the last computation in the proof of Lemma~\ref{lem:rect} with $S=0$ gives $\sum_t\pp{\hs-h_t}h_{t+1}-\delta_1\ge-E$.
\item If $i\ge2$, then $\delta_i\le h_{i+1}(h_i-\hs)\le h_i(h_i-\hs)\le t_2(t_2-\hs)$, because the square of size $h_i$ is not the first one and so $\hs<h_i\le t_2$. This is compensated by the term of $t_2$ in $\sum'$.
\end{itemize}
In all cases the total area of $t_1,\dots,t_N$ is at least $y^2+D(b-y)-E+\sum t_j(t_j-\hs)$, where the sum runs over the $j$ with $3\le j\le N$ and $t_j\ge\hs$. For $t_j<\hs$ the terms $t_j(t_j-\hs)$ are not positive, and each square after $t_N$ contributes $t_j^2\ge t_j(t_j-\hs)$ to $V$. Hence $V\ge y^2+D(b-y)-E+\sum_{j\in J}t_j(t_j-\hs)$, a contradiction.
\end{proof}

\section{Boxes and layouts}\label{sec:layout}

From now on we consider sequences $x_1\ge x_2\ge\cdots\ge0$ with $\sum_ix_i^2\le1$ and call them \emph{admissible}.

A \emph{box} consists of intervals $[l_i,r_i]$ for $1\le i\le40$. A sequence $x$ lies in the box if $l_i\le x_i\le r_i$ for $i\le40$. The box does not restrict the sizes $x_{41},x_{42},\dots$.

\paragraph{Cutting steps.}
We start with one free rectangle with sides $W$ and $H$. A \emph{cutting step} takes a free rectangle and places the next $p\ge1$ squares $x_f,\dots,x_{f+p-1}$ in a row that starts in a corner and runs along one side. Let $L$ be the side along the row, $O$ the other side, and $\Sigma=x_f+\cdots+x_{f+p-1}$. The part of the free rectangle outside the $\Sigma\times x_f$ rectangle that contains the row is cut into two new free rectangles in one of two ways (Figure~\ref{fig:shelf}, right), where the first number is the side along the row:
\begin{itemize}
\item type 0: $L\times(O-x_f)$ and $(L-\Sigma)\times x_f$,
\item type 1: $(L-\Sigma)\times O$ and $\Sigma\times(O-x_f)$.
\end{itemize}

\paragraph{Layouts.}
A \emph{layout} consists of an integer $k\ge1$; side lengths $W(x)$ and $H(x)$ that are linear functions of $x_1,\dots,x_k$; cutting steps that place the squares $x_1,\dots,x_{k-1}$, each exactly once; and a list of $m\ge0$ different free rectangles that remain, with a shelf direction and an integer $n_j\ge1$ for each. Their side lengths $a_j(x)$ and $b_j(x)$ are linear functions of $x$. The \emph{conditions} of the layout are
\begin{enumerate}[label=(\alph*)]
\item $L-\Sigma\ge0$ and $O-x_f\ge0$ for every cutting step,
\item $a_j(x)-n_jx_k\ge0$ for every rectangle in the list,
\item $\sum_{i<k}x_i^2-1+T(x)>0$, where $T(x)$ is the right-hand side of \eqref{eq:A} for the rectangles in the list and $y=x_k$. If $m=1$, the bound of Theorem~\ref{thm:B} may be used instead, with the sizes $x_{k+2},\dots,x_{k+1+q}$ as the additional terms, where $k+1+q\le40$.
\end{enumerate}
The terms $E_j$ in $T(x)$ are not polynomials. In the proof trees of Section~\ref{sec:tree} and in the certificates, every $E_j$ is therefore replaced by a constant that is not smaller than its maximum over the box, and the same constants are used when condition (c) becomes an assumption. This makes condition (c) stronger, and its left-hand side becomes a polynomial of degree~$2$.

\begin{lemma}\label{lem:layout}
Suppose that $W(x)H(x)\le\alpha$ for all $x$ in a box. If an admissible sequence $x$ lies in the box and satisfies all conditions of the layout, then all squares of $x$ can be packed into a rectangle of area at most $\alpha$.
\end{lemma}
\begin{proof}
By (a) all free rectangles that occur have nonnegative sides, they do not overlap, and the squares $x_1,\dots,x_{k-1}$ lie in their places. The later squares of a row are not larger than its first square, so they are not higher than $x_f$. The total area of the tail $x_k,x_{k+1},\dots$ is at most $1-\sum_{i<k}x_i^2$. By (b), (c) and Theorem~\ref{thm:A} or~\ref{thm:B} the tail can be packed into the free rectangles in the list. For $k=1$ there is no cutting step. Then the tail is the whole set. By (b) the side along the shelves is at least $x_1$. The other side is at least $x_1$ as well, because otherwise $T(x)\le\sum_ix_i^2\le1$, which contradicts (c).
\end{proof}

If $m=0$, condition (c) says $\sum_{i\le k}x_i^2>1$. No admissible $x$ satisfies it, so such a layout is used only for boxes, or parts of boxes, that contain no admissible sequence.

The side lengths have the form
\[ W(x)=W_0+a\,U(x),\qquad H(x)=H_0-b\,U(x),\qquad U(x)=\sum_{i\le k}e_i(x_i-m_i),\qquad ab\ge0, \]
where $m_i$ is the midpoint of $[l_i,r_i]$. Then
\[ WH=W_0H_0+(aH_0-bW_0)U-abU^2\le W_0H_0+|aH_0-bW_0|\max|U|, \]
so the assumption $WH\le\alpha$ is verified by comparing two numbers.

\section{Proof trees}\label{sec:tree}

\begin{lemma}\label{lem:comb}
Let $f_0,\dots,f_r$ be polynomials and $\theta_0,\dots,\theta_r\ge0$. If $f_1(x),\dots,f_r(x)\le0$ and $\sum_i\theta_if_i(x)>0$, then $f_0(x)>0$. If $f_1(x),\dots,f_r(x)\le0$, $\theta_0>0$ and $\sum_i\theta_if_i(x)\ge0$, then $f_0(x)\ge0$.
\end{lemma}
\begin{proof}
In both cases $\theta_0f_0(x)\ge\sum_i\theta_if_i(x)$. In the first case the right-hand side is positive, so $\theta_0>0$ and $f_0(x)>0$. In the second case divide by $\theta_0>0$.
\end{proof}

A \emph{proof tree} for a box is a finite tree. Each node has a layout with $WH\le\alpha$ on the box and a list of \emph{assumptions}, which are polynomials that are known to be nonpositive at the points considered at this node. The list of the root is empty. Each condition of the layout is treated in one of three ways.
\begin{enumerate}[label=(\roman*)]
\item The condition holds on the whole box.
\item A combination of the polynomial of the condition, the assumptions and the differences $x_{i+1}-x_i\le0$ with nonnegative multipliers is positive on the whole box. By Lemma~\ref{lem:comb} the condition holds at all points of the box that satisfy the assumptions. (For the linear conditions (a) and (b) it is enough that the combination is nonnegative and that the multiplier of the condition is positive.)
\item There is a child node whose list of assumptions is the list of the node together with the polynomial $f$ of the condition, that is, with the statement $f(x)\le0$.
\end{enumerate}

\begin{lemma}\label{lem:tree}
If a box has a proof tree, then for every admissible sequence in the box all squares can be packed into a rectangle of area at most $\alpha$.
\end{lemma}
\begin{proof}
Let $x$ be such a sequence and start at the root. Suppose that all assumptions of the present node hold at $x$. If all conditions of its layout hold at $x$, apply Lemma~\ref{lem:layout}. Otherwise some condition fails at $x$. It is not treated by (i) or (ii), so there is a child node for it, and all assumptions of the child hold at $x$. Go to the child. The tree is finite, so the first case occurs after finitely many steps.
\end{proof}

\section{Covering all sets}\label{sec:cover}

The intervals of a box can be made smaller without losing admissible sequences. By the order we may replace $r_i$ by $\min(r_i,r_{i-1})$ and $l_i$ by $\max(l_i,l_{i+1})$. For $0\le m<i$ we have
\[ (i-m)\,x_i^2\ \le\sum_{m<j\le i}x_j^2\ \le\ 1-\sum_{j\le m}l_j^2-\sum_{i<j\le40}l_j^2, \]
which gives an upper bound for $x_i$. If $\sum l_i^2>1$, or if $r_i<l_i$ for some $i$, then the box contains no admissible sequence.

A \emph{certificate} for $\alpha$ is a binary tree of boxes. The root is the box with all intervals equal to $[0,1]$. An inner node divides its box at a value $v$ of one coordinate $i$ into the two boxes given by $x_i\ge v$ and $x_i\le v$. The intervals of the root box and of every new box are made smaller as described above. Every leaf is a box that contains no admissible sequence or a box with a proof tree.

\begin{theorem}\label{thm:sound}
If there is a certificate for $\alpha$, then every set of squares of total area at most $1$ can be packed into a rectangle of area $\alpha$.
\end{theorem}
\begin{proof}
Every admissible sequence lies in the root box, and if it lies in the box of an inner node, it lies in at least one of the two boxes of its children. So it lies in some leaf. By Lemma~\ref{lem:tree} the squares can be packed into a rectangle of area at most $\alpha$. Make one side longer to get area exactly $\alpha$.
\end{proof}

\section{The certificate and the programs}\label{sec:comp}

The certificates and the programs are available at~\cite{data}. Appendix~\ref{app:format} describes the file format. All numbers in the files are integers. The proof uses the numbers only through the conditions of Sections~\ref{sec:layout} to~\ref{sec:cover}, so it does not matter how they were found. Table~\ref{tab:cert} shows the size of the two certificates.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
 & bound $1.29$ & bound $1.3698$ \\ \midrule
$2^{40}\alpha$ & $1418369999831$ & $1506111027727$ \\
boxes with a proof tree & $2\,484\,170$ & $1\,606$ \\
divisions of a box & $2\,484\,169$ & $1\,605$ \\
nodes of the proof trees & $20\,277\,634$ & $9\,040$ \\
largest $k$ & $18$ & $12$ \\
size in bytes & $4\,658\,810\,486$ & $1\,531\,878$ \\
\bottomrule
\end{tabular}
\caption{The two certificates. No leaf is empty.}
\label{tab:cert}
\end{table}

\paragraph{How the certificate was found.}
A search program treats one box at a time. It chooses sample points in the box, constructs layouts by a beam search, prefers layouts that work for many sample points, and determines the multipliers for (ii) by small linear programs. If it does not find a proof tree, it divides the box. The computation for $1.29$ took about five hours with $12$ processes on a desktop computer ($187\,499$ seconds of processor time). The search uses floating-point numbers and need not be trusted.

\paragraph{The programs.}
Three programs check a certificate completely. They follow the divisions from the root box, so a missing part is an error.
\begin{itemize}
\item \texttt{check3} uses $128$-bit integers. To show that a quadratic polynomial is positive on a box, it divides the box and computes lower bounds with integers.
\item \texttt{checkb} was written from the description of the format and shares no code with \texttt{check3}. It uses $64$-bit integers for linear polynomials. For quadratic polynomials it uses interval arithmetic with outward rounding and McCormick estimates~\cite{McC}, and it divides the box.
\item \texttt{nc} was written by a separate AI session from the text of the proof and the description of the format, before that session had seen the other programs. It uses exact integer arithmetic for all decisions.
\end{itemize}
All three programs accept both certificates. For the bound $1.29$ they took between $6$ and $22$ minutes on one thread of a desktop computer, and for $1.3698$ about one second or less. The programs report different numbers of conditions ($242\,182\,171$ for \texttt{check3} and $256\,178\,566$ for the other two), because \texttt{check3} does not look at the data that belong to a linear condition of type (i). Appendix~\ref{app:exact} explains why the arithmetic of the programs is rigorous. The smallest positive lower bound that \texttt{nc} computes for a combination with multipliers, divided by its largest multiplier, is $4.9\cdot10^{-13}$. The exact minimum of this polynomial is $1.16\cdot10^{-5}$ in the same units. In at least one node the area condition $WH\le\alpha$ holds with a margin of exactly $2^{-40}$.

\paragraph{Result.}
The certificate for $1418369999831/2^{40}$ satisfies all conditions. Theorem~\ref{thm:main} follows from Theorem~\ref{thm:sound}.

\section{Formalization in Lean}\label{sec:lean}

The written part of the proof has been formalized in Lean~4 \cite{Lean} with Mathlib \cite{Mathlib}. The formal statement \texttt{moser\_bound} says: if the conditions of the format hold for a tree with the value $\alpha=N_\alpha/2^{40}$, then for every sequence of nonnegative sizes $x_0\ge x_1\ge\cdots$ whose squares have the sum $1$ there are positive numbers $W$ and $H$ with $WH=\alpha$ and positions of all squares in the $W\times H$ rectangle such that any two squares are separated in one of the two directions. The packing procedure does not occur in the statement. The formalization contains Lemmas~\ref{lem:row} to~\ref{lem:tree}, Theorems~\ref{thm:A} and~\ref{thm:B} (called \texttt{tailA} and \texttt{tailB}), Theorem~\ref{thm:sound}, and the rules for making a box smaller in the form in which the programs use them, including the rounding to integers. It uses only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The computation was not done inside Lean. That the certificate satisfies the conditions rests on the three programs, on the compiler and on the computer.

\section{Tests}\label{sec:tests}

The following tests are not part of the proof. They were made to find mistakes.
\begin{itemize}
\item \emph{Theorems~\ref{thm:A} and~\ref{thm:B}.} For $20\,349$ choices of the parameters, a search program looked for sets of small total area for which the procedure fails. The smallest ratio of this area to the bound of the theorem was $1.0000216$ for Theorem~\ref{thm:A} and $1.0000025$ for Theorem~\ref{thm:B}. No ratio was below $1$.
\item \emph{Explicit packings.} In $7\,769\,141$ test runs with $5\,108\,339$ sets, coordinates of all squares were computed from the layouts in the certificate for $1.29$, and it was checked that no two squares overlap and that no square leaves the rectangle. (A set on the boundary between two boxes was used for both boxes.) The sets were chosen such that every leaf of the certificate was reached at least once. No violation occurred. The program \texttt{simulate.py} in the archive makes the same kind of test for random sets.
\item \emph{Impossible bounds.} The value $1.24$ is smaller than the known lower bound. All $3604$ manipulated or randomly generated certificates for this value were rejected by \texttt{nc}.
\item \emph{Damaged certificates.} Parts of the two certificates were changed in about twenty ways, for example by changing a multiplier, the number $n_j$ or the position of a division. Every damaged certificate that was accepted was found to be still correct. Of $2819$ damaged certificates that were given to all three programs, $91$ were accepted only by \texttt{check3}. In these cases the change concerned a condition that holds on the whole box, and \texttt{check3} skips the data of such a condition.
\end{itemize}

\section{Relation to earlier work}\label{sec:prior}

The general plan is that of Hougardy~\cite{H11}: divide the possible sizes of the largest squares into finitely many cases, fix the places of these squares, use a theorem on shelf packing for the others, and let a computer find and check the cases. According to \cite[Section~2]{H11}, the proofs of Kleitman and Krieger \cite{KK70,KK75} and of Novotn\'y~\cite{N96} take a similar approach. In \cite{H11} the tail is packed into one rectangle with the theorem of Meir and Moser~\cite{MM68}, which we know from \cite{H11}. The procedure of Section~\ref{sec:shelf} is known as next-fit decreasing height \cite{CGJT}, and the proofs of Theorems~\ref{thm:A} and~\ref{thm:B} use the standard idea of estimating the area of a shelf with the first square of the next shelf. It is also known that such estimates improve if several items fit into each shelf: Coffman, Garey, Johnson and Tarjan~\cite{CGJT} give refined bounds for rectangles of restricted width and for squares (we know this paper only from its abstract), and van Stee~\cite{vS} proved that next-fit decreasing height fills at least $9/16$ of every unit square, except possibly the last one, if all squares have size at most $1/3$ (cited from \cite[Section~2]{SS}). Zernisch~\cite{Z11} generated proofs with a quadratic programming approach that allows dependencies among the intervals. We know this from \cite[Section~9]{H11}: the proofs become much smaller, but at that time the method was so slow that it reached only bounds around $1.5$. Our programs \texttt{check3} and \texttt{checkb} were written after the program \texttt{CheckProof.cpp} from \cite{H14} had been read. No code was taken from it.

Rectangles whose side lengths depend on the sizes of the largest squares were used before. Moon and Moser~\cite{MM67} proved that a square of side $x_1+\sqrt{1-x_1^2}$ is sufficient (quoted from \cite{N96}). Novotn\'y~\cite{N96} uses sides like $x_1+x_2$ and $x_1+x_2+x_3$, and he chooses among eight layouts according to nine regions for $(x_1,x_2)$. In the present work the linear functions are chosen by a computer for each box. The theorems of Kleitman and Krieger \cite{KK70,KK75} are about two fixed rectangles, $1\times\sqrt3$ and $\sqrt2\times2/\sqrt3$ \cite{Neu}.

We have not found the following parts in the literature that we could read: Theorems~\ref{thm:A} and~\ref{thm:B} in this form, the use of several free rectangles for the tail with a common bound, and the proof trees in which a failed condition is passed on as an assumption. Related to the second part is Lemma~6 of Neuwohner~\cite{Neu}. It shows that sufficiently small squares can be packed into the whole region that the large squares leave uncovered if their total area is below one common bound; its proof does not use shelves. Our statement does not mean that these parts are new. In particular we could not read \cite{MM67,MM68,KK70,KK75,N95,N99,Z11,Ilhan,Platz} and the full texts of \cite{Z12,CGJT,vS}.

Several papers treat related questions. Neuwohner~\cite{Neu} reduces Moser's problem to a bounded number of squares. Jo\'os~\cite{Joos} considers the squares with sides $1/2,1/3,1/4,\dots$, and Chmielewska, Marciniak and Marciniak~\cite{CMM} and Zernisch~\cite{Z12} study related packing problems (we know the last two only from their abstracts). Badger~\cite{Bad7,Bad8} determines the smallest square that contains seven or eight given squares; there the container is a square and the sizes are prescribed (we know these papers only from their abstracts). The paper~\cite{KKu} has the words ``necessary bound'' in its title. It shows that, for every fixed number of at least five squares, no area smaller than $(2+\sqrt3)/3$ is always sufficient. Its Theorem~2 can be read as if this area were always sufficient, but the paper does not contain a proof of that, and it quotes the bound of \cite{H11} for general sets.

The bounds in Table~\ref{tab:bounds} are the best ones that we found in searches between 24 and 26 December 2026 (web search, arXiv, the preprint server Hexagon, the registry of Lean proofs Palomar, Zenodo, GitHub, and the papers that cite \cite{H11} according to OpenAlex and Semantic Scholar). Nine of the $26$ citing papers had no abstract, and we did not see their content. Theses are often missing in such lists.

\section{Limits of the method}\label{sec:limits}

The bound $1.29$ is probably not the limit of the method, but the cost grows quickly. The number of boxes is $513$ for $1.40$, $1606$ for $1.3698$ and $2\,484\,170$ for $1.29$. For ten parts of the certificate that took a long time, the search for the bound $1.28$ needed about $7.6$ times as much time as for $1.29$, after its settings had been changed for this bound; with the old settings, four of the ten parts were not finished within the time limit. In a numerical experiment, which proves nothing, we looked for sets that are difficult for the method even if all sizes are known exactly. If at most $15$ squares get fixed places, there are sets for which the method needs area about $1.286$, and with at most $17$ squares there are sets for which it needs about $1.274$. These numbers are not lower bounds for $A$. So a smaller bound needs layouts with more squares.

\section{Use of AI and the role of the author}\label{sec:ai}

\paragraph{What was done by AI.} The method, the proof, the certificate, the programs, the formalization, the tests and the text of this paper were produced by the AI system Claude Opus 5.6 (Anthropic), used through Claude Code from 24 to 26 December 2026. The work was divided among several sessions. A session is a separate conversation with the AI system. It knows the work of the other sessions only from files and from the messages that it receives. One session developed the method and wrote the proof, the certificate, the search program and the programs \texttt{check3} and \texttt{checkb}. A separate session derived all steps of the proof again, formalized the written part in Lean, wrote the program \texttt{nc} before it looked at the other programs, made the tests of Section~\ref{sec:tests}, and compared the statements about earlier work with the sources. It found no error in the proof and none in the certificate. It found a weakness of the original version of \texttt{check3}: a forged certificate with very large multipliers could make the $128$-bit arithmetic overflow and could be accepted. The multipliers in our certificates are at most $2^{22}$, and a run with overflow detection confirmed that no overflow occurs for them. The published version limits the size of the numbers. The session also found a false remark on the theorem of Meir and Moser, an inaccurate sentence in the description of the format, and missing references to earlier work. They are corrected here. A third session coordinated the work, wrote this text and prepared the programs for publication. A fourth session checked the text and the archive before publication. It read the paper before it opened the other documents and wrote from Appendix~\ref{app:format} alone a program that confirmed the certificate for $1.3698$ with exact arithmetic. It ran \texttt{check3}, \texttt{checkb} and \texttt{nc} on the unpacked archive with the certificate for $1.29$, compared the published programs with the versions that had been verified, built the Lean files again, and compared the statements about earlier work with the sources that it could read. It found no error in the lemmas and theorems. Corrections that it proposed, among them of several statements about earlier work, have been made in this version.

\paragraph{What was done by the author.} The author initiated the project of attacking open problems with AI, decided to work in parallel on three problems that the AI system had recommended, among them this one, started the research session and the verification session on a personal computer (the instructions for both were drafted by the AI system), suggested two ways of dividing the computing time among the projects, and approved the one that gave priority to those closest to a result. When the bound $1.32$ had been reached and a long computation for $1.30$ was running, the author asked whether the proof could be found by a different way of computing. The changes of the search that followed this question reduced the number of boxes in a random sample of ten parts of that computation by a factor of about $15$ and made the bound $1.29$ possible on one computer. The author obtained the paper~\cite{KKu}, which the AI system could not access, asked that Lean be used in the verification where it is needed or recommended, decided to stop at $1.29$, and decided to publish the result after a separate session had checked the text and the archive.

\paragraph{Limits.} The author has no mathematical training beyond school level and did not check the mathematical argument personally. The claim that the theorem is correct rests on the written proof, its formalization and the programs, which anyone can read and run. The proof and its verification were produced by the same AI model, so errors that this model tends to overlook could have remained undetected; the formalization reduces this risk for the written part. No mathematician has reviewed the paper so far. Comments and corrections are welcome. Questions about the mathematics will be answered with the help of an AI system.

An AI system cannot take responsibility for a publication and is therefore not listed as an author.

\appendix

\section{Format of the certificate}\label{app:format}

A certificate is a text of decimal integers and a few capital letters, separated by blanks or line breaks. Put $N=2^{20}$. Lengths are measured in units of $1/N$.

\paragraph{Boxes.} A box is given by integers $l_i\le r_i$, $1\le i\le40$, with the meaning $x_i\in[l_i/N,r_i/N]$. In the root box $l_i=0$ and $r_i=N$. Every new box (the root and both parts of a division) is made smaller by the following steps, once and in this order.
\begin{enumerate}[label=\arabic*.]
\item For $i=2,\dots,40$ put $r_i\leftarrow\min(r_i,r_{i-1})$. For $i=39,\dots,1$ put $l_i\leftarrow\max(l_i,l_{i+1})$.
\item Let $P_0=0$ and $P_i=l_1^2+\cdots+l_i^2$. If $P_{40}>N^2$, the box is empty.
\item For $i=1,\dots,40$ put $R=N^2-(P_{40}-P_i)$, $q=\min_{0\le m<i}\lfloor(R-P_m)/(i-m)\rfloor$, $t=\lfloor\sqrt q\rfloor+1$ and $r_i\leftarrow\min(r_i,t)$; for $i>1$ also $r_i\leftarrow\min(r_i,r_{i-1})$. If $r_i<l_i$, the box is empty.
\end{enumerate}
Below, $l_i$ and $r_i$ are the values after these steps, and $m_i=(l_i+r_i)/(2N)$.

\paragraph{The tree.} The main file starts with \texttt{MOSER3} and an integer $N_\alpha$, where $\alpha=N_\alpha/N^2$. Then the tree of the root box follows, and the word \texttt{END} is last. For an empty box nothing is written. Otherwise the tree of a box is one of the following.
\begin{itemize}
\item \texttt{S} $i$ $v$: the box is divided at $x_i=v/N$. The tree of the part $x_i\ge v/N$ comes first, then the tree of the part $x_i\le v/N$.
\item \texttt{P} followed by a node: the proof tree of the box.
\item \texttt{T} $d$: the tree is in the file \texttt{t}$d$\texttt{.txt}, where $d$ is written with six digits. This file contains one tree and then the letter \texttt{E}. It may contain \texttt{T} again. Making the box smaller again when the file is opened does not change it.
\end{itemize}

\paragraph{Nodes.} A node is a list of integers in this order.
\begin{enumerate}[label=\arabic*.]
\item $k$ and the number of cutting steps, and for each step four numbers $j,d,c,p$.
\item $W_0,H_0,a,b$; if at least one of $a$ and $b$ is not zero, also $e_1,\dots,e_k$. The side lengths are $W(x)=W_0/N+(a/4096)U(x)$ and $H(x)=H_0/N-(b/4096)U(x)$ with $U(x)=\sum_{i\le k}e_i(x_i-m_i)$.
\item The number $m$ of rectangles for the tail, and for each of them three numbers $j,t,n$. The value $m=0$ is allowed.
\item The number $q$ of additional sizes for Theorem~\ref{thm:B}.
\item The number of the listed conditions, and for each of them one of the two forms
\[ c\quad1\quad\theta_0\quad n_a\ (i\ \theta)\ \ldots\ (i\ \theta)\quad n_o\ (i\ \theta)\ \ldots\ (i\ \theta)\qquad\text{or}\qquad c\quad2\quad\text{(a node)}. \] Here $c$ is the number of the condition, $n_a$ is the number of pairs $(i,\theta)$ for assumptions, and $n_o$ is the number of pairs for differences $x_{i+1}-x_i$.
\end{enumerate}

\paragraph{Cutting steps.} The free rectangles are numbered from $0$. Number $0$ is the $W(x)\times H(x)$ rectangle, with horizontal side $W(x)$. The step $j,d,c,p$ places the next $p$ squares in rectangle $j$, in a horizontal row if $d=0$ and in a vertical row if $d=1$. In the notation of Section~\ref{sec:layout}, rectangle $j$ becomes $L\times(O-x_f)$ for $c=0$ and $(L-\Sigma)\times O$ for $c=1$. The other new rectangle gets the next number.

\paragraph{Rectangles for the tail.} The numbers $j,t,n$ mean that the free rectangle with the number $j$ is used with shelves in the horizontal direction ($t=0$) or in the vertical direction ($t=1$) and with the integer $n$. The order in the list is the order in Theorem~\ref{thm:A}. So below, $a_1$, $b_1$ and $n_1$ belong to the first rectangle in the list.

\paragraph{Conditions.} The conditions of a node are numbered from $0$. For the cutting step number $s$ (counted from $0$) the conditions $2s$ and $2s+1$ are $L-\Sigma\ge0$ and $O-x_f\ge0$. If there are $w$ steps, the conditions $2w,\dots,2w+m-1$ are $a_j(x)-n_jx_k\ge0$. The last condition, number $2w+m$, is
\[ \sum_{i\le k}x_i^2-1+\sum_{j}\frac{n_j}{n_j+1}a_j(x)\bigl(b_j(x)-x_k\bigr)-\sum_jE_j+\sum_{i=k+2}^{k+1+q}x_i\Bigl(x_i-\frac{a_1(x)}{n_1+1}\Bigr)>0 . \]
Here $E_j$ is a number: it is the value in Theorem~\ref{thm:A} with $a_j+y-b_j-S_j$ replaced by its maximum over the box. A program may use a larger number, but it has to use the same number when the condition becomes an assumption.

The area condition is $W_0H_0+|aH_0-bW_0|\,U_2/(2\cdot4096)\le N_\alpha$ with $U_2=\sum_i|e_i|(r_i-l_i)$, and $ab\ge0$ is required.

A condition that holds on the whole box need not be listed. If it is listed, its data may be checked or skipped. Every other condition has to be listed. The form $c\ 1\ \ldots$ corresponds to (ii) in Section~\ref{sec:tree}, with multipliers that are nonnegative integers. In such a combination all polynomials are taken as they are written in this appendix, with the real numbers $x_i\in[0,1]$ (and not the integers in units of $1/N$) as variables. The assumptions are numbered from $0$ in the order in which they were added on the path from the root. The form $c\ 2\ \ldots$ corresponds to (iii); the condition is added at the end of the list of assumptions.

\paragraph{Ranges.} A program should check that $1\le i\le40$ for \texttt{S} $i$ $v$; $1\le k\le40$; $W_0,H_0>0$; $d$, $c$ and $t$ are $0$ or $1$; $p\ge1$; the steps use the squares $1,\dots,k-1$ exactly; the numbers $j$ belong to existing rectangles, and the numbers of the rectangles for the tail are different; $1\le n\le15$; if $q>0$, then $m=1$ and $k+1+q\le40$; the numbers of conditions, assumptions and differences ($1\le i\le39$) are valid; no condition is listed twice. In our certificates $W_0$ and $H_0$ are at most $2^{23}$, $|a|$ and $|b|$ at most $2^{17}$, $|e_i|$ at most $16$, and the multipliers at most $2^{22}$. The program \texttt{check3} rejects larger numbers.

\section{Why the arithmetic is rigorous}\label{app:exact}

\paragraph{\texttt{check3}.} After multiplication by a common factor all polynomials have integer coefficients, except for the numbers $E_j$, which are rounded up to integers. Lower bounds are computed with $128$-bit integers. Before a combination with multipliers is formed, the program estimates the sum of the absolute values of all terms and stops if it exceeds $2^{120}$. Intermediate results are at most $16$ times as large, so no overflow is possible.

\paragraph{\texttt{checkb}.} Linear conditions are checked with integers. For combinations with multipliers and for quadratic polynomials, every operation is followed by an enlargement of the interval by the relative amount $2.3\cdot10^{-16}$ and the absolute amount $10^{-300}$. The first number is larger than twice the relative rounding error $2^{-53}$ of double precision, so it covers the error of the operation and the error of the enlargement itself. If the compiler combines a multiplication and an addition into one operation, the error becomes smaller.

\paragraph{\texttt{nc}.} All coefficients are integers with the common denominator $720720\cdot(8192N)^2$, where $720720$ is divisible by $2,3,\dots,16$; again only the $E_j$ are rounded up. Before a combination is formed, the program checks that a sum of absolute values is below $2^{125}$. All partial sums are at most three times this sum, so they are below $2^{127}$. Floating-point numbers are used only for this estimate, with a safety margin, and for statistics. To show that a polynomial is positive on a box, the program computes a lower bound from tangents. If this is not sufficient, it fixes variables in which the polynomial is monotone, goes to the two faces of the box for variables in which it is concave, or divides the box at an integer point. Each of these steps preserves the minimum or covers the box. If the value at the midpoint is not positive (for linear conditions: if it is negative), the certificate is rejected.

\end{document}